\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[unicode,colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Counting plexes in Latin squares},pdfauthor={Emma Vine},
  pdfsubject={Latin squares and asymptotic enumeration},
  pdfkeywords={Latin square, plex, duplex, transversal, finite group, permanent}}
\usepackage[capitalise,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{corollary}{Corollary}{Corollaries}
\Crefname{corollary}{Corollary}{Corollaries}

\DeclareMathOperator{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}

\newcommand{\ov}{\overline}
\newcommand{\eps}{\varepsilon}

\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em #1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}

\newcommand{\ind}{\mathbf{1}}
\newcommand{\A}{\mathcal A}
\newcommand{\calD}{\mathcal D}
\newcommand{\cS}{\mathcal S}

\newcommand{\ab}{\mathrm{ab}}
\newcommand{\hexag}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\allowdisplaybreaks[1]

\newcommand{\leanabstract}{The three theorems and the existence corollary have been verified in Lean 4.}
\newcommand{\leansection}{%
\section*{Formal verification}

The accompanying development uses Lean 4.36.0 and Mathlib 4.36.0.
The statements appear in \texttt{Challenge.lean} and the proofs
are imported by \texttt{Solution.lean}. In the namespace
\texttt{LatinPlexes}, \texttt{universal\_upper} and
\texttt{abelian\_sharp} are the two parts of \cref{thm:maximum}.
The next two theorems are \texttt{group\_estimate} and
\texttt{partial\_estimate}, and \cref{cor:one} is
\texttt{one\_short}. The counted objects are finite sets of cells.
At size $rn$ the bounds on the degrees force equality in all three
parts. Groups come with a bijection to the $n$ labels. Each error
tolerance precedes the threshold, which precedes the choice of
square or group.

The formal proof uses weighted localization and a uniform $o(1)$
error for each stationary term before summation. The exact comparison
under $D_\chi$ and the derivative argument in \cref{lem:slice}
give sharper intermediate bounds on paper. In \cref{lem:character}
Lean transfers a high value to the flat array and obtains a nearby
stationary tuple. Left translation and uniqueness up to phases
show that the first component is proportional to a character.
Separation then identifies the original direction. The extraction
in \cref{prop:simple} uses real analyticity in $t$ on $(0,4/3)$
after taking the coefficient limit. The five formal statements
exclude the sharper intermediate bounds, the order-$16$ comparison,
the historical reductions, \cref{rem:flat} and numerical order thresholds.
}

\begin{document}
\title{Counting plexes in Latin squares}
\author{Emma Vine}
\email{emma.vine000@gmail.com}
\date{December 30, 2026}
\begin{abstract}
An $r$-plex in a Latin square of order $n$ is a set of cells meeting
each row, column and symbol exactly $r$ times. For every fixed even
$r\ge2$, every abelian group table has asymptotically as many
$r$-plexes as the best Latin square of its order. For the same fixed even $r$, the number of $r$-plexes in the
table of any group $G$ of order $n$ is asymptotic to
\[
 |G^{\rm ab}|\,
 \frac{((rn)!)^2}{n^{rn}(r!)^{3n}}
 \exp\left(-\frac{1+(r-1)^3}{2r}\right).
\]
For every fixed $r\ge1$ and $h\ge1$, we give an asymptotic formula
for the number of sets of $rn-h$ cells meeting each row, column and
symbol at most $r$ times. The answer is uniform over all Latin
squares.
\leanabstract
\end{abstract}
\maketitle
\section{Introduction}

How many ways are there to choose two cells in every row of a
Latin square, using each column and each symbol exactly twice?
It is open whether such a set, called a \emph{duplex}, always
exists for order at least two. We show that the addition table of \emph{any}
abelian group of large order is asymptotically extremal for this
count. The same holds for every fixed even multiplicity.

Let $L$ be a Latin square of order $n$. We call its row names, column
names and symbols the letters of three disjoint parts. A \emph{partial
$r$-plex} is a set of cells in which each letter occurs at most $r$
times. An \emph{$r$-plex} has exactly $r$ occurrences of every letter.
Equivalently it is a partial $r$-plex of size $N=rn$. We count sets,
so cells are distinct and there is no ordering or colouring of them.
Write $K_{r,k}(L)$ for the number of partial $r$-plexes of size $k$.

Put $(N)_k=N!/(N-k)!$ and
\begin{equation}\label{eq:scale}
 c_r=\exp\left(-\frac{1+(r-1)^3}{2r}\right),\qquad
 A_{r,k}=\frac{r^k (N)_k^3}{k!\,N^k(r!)^{3n}},\qquad
 A_{r,N}=\frac{(N!)^2}{n^N(r!)^{3n}}.
\end{equation}
All limits are as $n\to\infty$. The positive integer $r$ is fixed.
All errors are uniform in the indicated squares or groups.

\begin{theorem}\label[theorem]{thm:maximum}
Every Latin square of order $n$ satisfies
\[
 K_{r,N}(L)\le (1+o(1))\,n c_r A_{r,N}.
\]
For even $r$, every abelian group table of order $n$ has
$(1+o(1))\,n c_r A_{r,N}$ such plexes.
\end{theorem}

For $r=1$ the plexes are transversals. The addition table of an even
cyclic group has none. Indeed, summing the equations $x+y=z$ over
a transversal would force the sum of all group elements to be zero.
At even multiplicity the group dependence takes a particularly
simple form.

\begin{theorem}\label[theorem]{thm:group}
Let $r$ be even. In the multiplication table $L_G$ of a group $G$
of order $n$, put $q=|G^{\ab}|$, the order of its abelianization.
Then
\[
 K_{r,N}(L_G)=(1+o(1))\,q c_r A_{r,N}.
\]
\end{theorem}

Davis, Jedwab, Wanless and Wiebe~\cite[Theorem~1.1]{DJWW} counted
the duplexes in the table of $C_2^4$. They found
$7\,112\,932\,178\,789\,358\,720$. At this order the main term
$16e^{-1/2}(32!)^2/(16^{32}2^{48})$ is about
$7.01515\cdot10^{18}$, within $1.4\%$ of their count.

Omitting just one cell changes the answer. The dependence on the
group disappears, and the same formula works for every Latin square.

\begin{theorem}\label[theorem]{thm:partial}
For every fixed integer $h\ge1$, put $k=rn-h$. Then
\[
 K_{r,k}(L)=(1+o(1))\,c_r A_{r,k}.
\]
\end{theorem}

\begin{corollary}\label[corollary]{cor:one}
For every fixed $r\ge1$, every sufficiently large Latin square of
order $n$ has a partial $r$-plex of size $rn-1$.
\end{corollary}

At $r=2$, a completion requires the deficient row and column to
meet in an unused cell bearing the deficient symbol. Even the
first requirement can fail. In the addition table of $C_4$, take
$(0,0)$ and the six cells $(x,y)$ with $x,y,x+y$ all nonzero.
The unique deficient row, column and symbol are all labelled zero,
but $(0,0)$ is already used. The conjecture that every Latin square
of order at least two has a duplex is attributed to Rodney by
Wanless~\cite{Wanless,Survey}, who also discusses stronger questions
about partitions into plexes.
At $h=r^2$, \cref{thm:partial} counts sets of size $r(n-r)$.
This gives the fixed-$r$, sufficiently large order case of
Ballif's Conjecture~16~\cite{Ballif}. The order threshold here
may depend on $r$.

\subsection{Earlier results}

Kline~\cite[Theorems~1 and~14]{Kline} determines the logarithm of
the maximum number of $r$-plexes and, when they exist, the logarithm
of their number in group tables. To see the connection with difference
matrices, normalize a column of three entries by right multiplication
to $(x,y^{-1},1)$. Its quotients are $x,y^{-1},xy$. Thus a set of
distinct normalized columns of index $r$ is precisely an $r$-plex of
$L_G$. Kline allows the index to grow. For fixed $r$, the error
in the logarithm is $o(n)$. We work at fixed index and obtain the
multiplicative factors in \cref{thm:maximum,thm:group}.

For transversals, Taranenko~\cite{Tar} and Glebov and Luria~\cite{GL}
give the exponential scale of the maximum. For the corresponding maximum
problem see also~\cite{Maximum}.
Eberhard, Manners and Mrazovi\'c~\cite{EMM} count transversals
in group tables satisfying the Hall--Paige condition. Their formula
already involves $q$. Partitions of group tables into transversals
are counted on the logarithmic scale in~\cite{Groups}.
Existence of even plexes in group tables also follows from known
results. A group satisfying Hall--Paige has a transversal and its
translates partition the table. In the remaining case there is a
partition into duplexes~\cite[Theorem~7]{Wanless}.

For partial transversals see Montgomery~\cite{Mont} on existence,
Tang and Zhao~\cite{TZ} on enumeration near full size and
Lee~\cite{Lee} on matching statistics. The case $r=1$ of
\cref{thm:partial} follows from~\cite[Theorem~A]{Partial}.
There is also a short reduction when $r=2$ and $h=1$.
Replace each letter by two copies. Independently for each cell,
fill its $2\times2$ block with either Latin square on the two
symbol copies, with equal probabilities. In the resulting Latin
square of order $2n$, a partial transversal meets a block at most
once, since opposite positions have the same symbol. Compare the
projection in~\cite[Proposition~2.1]{DJWW}. Thus Montgomery's
theorem already gives existence at size $2n-1$. Each admissible
set of $k=2n-1$ cells has $2^{3n}$ assignments of distinct copies
to the occurrences of each letter, and each assignment works with
probability $2^{-k}$. Averaging~\cite[Theorem~A]{Partial} gives
\cref{thm:partial} in this case, hence also the upper bound in
\cref{thm:maximum} for $r=2$ by deletion.

\subsection{Idea of the proof}

Make $r$ copies of every letter and allow all $r^3$ triples above
each cell, with weight $1/r$ each. This gives a weighted count in
which the same cell may be used several times. The difficulty is to
extract the contribution of the sets. Cloning the letters occurs
in Kline's proof~\cite[p.~16]{Kline}. For a related use of replicated
cells see Cavenagh and Mammoliti~\cite[Section~4]{CM}. Barvinok
uses random block permanents for contingency tables~\cite[Theorem~1.2]{Barvinok}.

We perturb the weights in each cell independently while keeping
all line sums equal to one. The two signs of the perturbation have
the same second moment. Their difference detects cells used at
least three times. What remains is a generating polynomial for
the cells used twice. Knowing it on a short interval suffices to
recover its constant term. For $h\ge2$ we must also control the
cost of leaving two copies of one letter unused. We make two slices
uniform and bound this cost by a full permanent.

\section{Copies of the letters}\label{sec:copies}

A three-dimensional array $T$ of order $N$ is \emph{polystochastic}
if its entries are nonnegative and sum to one on each line obtained
by fixing two coordinates. A \emph{diagonal} is a set of triples
with no repeated coordinate in any part. Put
\[
 P_k(T)=\sum_{|D|=k}\prod_{e\in D}T(e),\qquad
 V_{N,k}=\frac{(N)_k^3}{k!\,N^k},\qquad
 \kappa(T)=\frac{1}{N^2}\sum_e T(e)^2,
\]
where $D$ runs over diagonals. The constant array $1/N$ has
$P_k=V_{N,k}$. Write $U_N=V_{N,N}=(N!)^2/N^N$.
Since every entry of $T$ is at most one and the sum of all entries
is $N^2$, we have $0\le\kappa(T)\le1$.

Give each letter $x$ of $L$ copies $x_1,\dots,x_r$. The triples
$(x_i,y_j,z_\ell)$ with $z=L(x,y)$ form the block of the cell
$(x,y)$. Define $T_0$ to be $1/r$ on these blocks and zero elsewhere.
Every line meets one block in $r$ entries, so $T_0$ is polystochastic.
We call a polystochastic array $T$ on the copies \emph{admissible}
if $T$ vanishes outside the blocks and $T\ge T_0/2$.

Let $\calD_k$ be the diagonals of size $k$ supported on the blocks.
The projection of a triple in a block is the underlying cell.
Write $\cS_k\subseteq\calD_k$ for the diagonals with injective
projection, and call these diagonals \emph{simple}.
This distinction is essential for counting plexes as opposed
to multiplexes, which allow repetition~\cite{Multi}.

\begin{lemma}\label[lemma]{lem:lifts}
If $S$ is a partial $r$-plex of size $k$, put
$d_x(S)=r-\deg_S(x)$ for each of the $3n$ letters $x$.
There are exactly
\[
                  \frac{(r!)^{3n}}{\prod_x d_x(S)!}
\]
diagonals in $\cS_k$ projecting onto $S$.
\end{lemma}

\begin{proof}
For each letter $x$ assign distinct copies to its occurrences in $S$.
This gives $(r)_{\deg_S(x)}=r!/d_x(S)!$ choices independently for
each $x$. Each cell then specifies one triple. Conversely the unique
triple over each selected cell recovers all the assignments.
\end{proof}

We will use two estimates for the weighted sums.

\begin{proposition}\label[proposition]{prop:input}
For admissible $T$ one has, uniformly,
\begin{equation}\label{eq:test}
 \frac{P_k(T)}{b V_{N,k}}=\exp(-\kappa(T)/2)+o(1)
\end{equation}
in the following two cases.
\begin{enumerate}
\item $k=N-h$ for fixed $h\ge1$, $L$ arbitrary, $b=1$.
\item $k=N$, $L=L_G$, $r$ even, $b=|G^{\ab}|$.
\end{enumerate}
\end{proposition}

For the first case, Theorem~C of~\cite{Partial} gives, for every
polystochastic $T$ and every $k<N$,
\[
 \frac{P_k(T)}{V_{N,k}}=
    \exp\left(-\frac{\kappa(T)k^2}{2N^2}\right)
    \left(1+O(N^{-1/2})\right).
\]
Replacing $k^2/N^2$ by one in the exponent costs at most $h/N$
in the ratio. We prove the second case in \cref{sec:groups}.
The use of perturbations will require the estimate for all admissible
arrays, including ones whose entries vary from block to block.

\begin{proposition}\label[proposition]{prop:omit}
Let $k=N-h$ for fixed $h\ge2$. For any polystochastic array $T$ of
order $N$, write $P_k^{a,b}(T)$ for the sum restricted to diagonals
omitting distinct letters $a,b$ of the same part. Uniformly in the
array, part and pair,
\[
                     P_k^{a,b}(T)=o(V_{N,k}/N).
\]
\end{proposition}

We prove this in \cref{sec:omit}. It will be used only for the
passage from simple diagonals to ordinary counts at deficit at least two.

\section{Removing repeated cells}\label{sec:pivots}

\begin{proposition}\label[proposition]{prop:simple}
In each case of \cref{prop:input},
\[
                   |\cS_k|=(c_r+o(1))\,b r^k V_{N,k}.
\]
\end{proposition}

\begin{proof}
\emph{The local perturbation.}
For a pivot $a\in[r]$, put $v_a(i)=1-r\ind_{\{i=a\}}$.
In each block choose three independent uniform pivots $a,b',d$,
independently between blocks. Use the same three pivots throughout
a block. For real $|t|<1/(2r^3)$ set
\[
 T_t(x_i,y_j,z_\ell)=
 \frac{1+t v_a(i)v_{b'}(j)v_d(\ell)}{r}
 \quad\text{if }z=L(x,y)
\]
and set all other entries to zero. Since $|v_a(i)|\le r$, the
weights on the blocks are at least $1/(2r)$. Also
$\sum_i v_a(i)=0$ and $\sum_i v_a(i)^2=r(r-1)$.
Thus $T_t$ is admissible and the sum of squares in a block is
$r+t^2[r(r-1)]^3/r^2$. For every choice of pivots,
\begin{equation}\label{eq:kappa}
 \kappa(T_t)=\frac1r+2\alpha t^2,\qquad
 \alpha=\frac{(r-1)^3}{2r}.
\end{equation}

Fix $D\in\calD_k$. Suppose $D$ uses $m$ triples of a given block.
The $m$ copy indices in each part are distinct. On any $s$ of these
triples, the mean of the product of the $s$ values of $v_a$ is
\[
                    \frac{r-s}r+\frac sr(1-r)=1-s,
\]
according as the pivot misses or hits one of the indices. Expand the
product of the $m$ weights and average independently in the three
parts. After omitting the factor $r^{-m}$, the result is
\begin{equation}\label{eq:local}
              p_m(t)=\sum_{s=0}^m\binom ms(1-s)^3t^s .
\end{equation}
In particular $p_0=p_1=1$ and $p_2(t)=1-t^2$.

\emph{Comparing the signs.}
Fix $0<t<1/(2r^3)$. For $m\le r$, positivity of the original
weights and the signs of the coefficients give $0<p_m(t)\le1$.
Every odd term of positive degree in \eqref{eq:local} has a
nonpositive coefficient, so $p_m(-t)\ge p_m(t)$. For $3\le m\le r$
the terms of degree three alone give
\begin{equation}\label{eq:gain}
 p_m(-t)-p_m(t)\ge16\binom m3 t^3\ge16t^3p_m(t).
\end{equation}
Write $m_e(D)$ for the multiplicity over cell $e$, and put
$w=1/(b r^k V_{N,k})$. By independence between blocks,
\begin{align*}
 H(t)&=\frac{\E P_k(T_t)}{b V_{N,k}}
     =w\sum_{D\in\calD_k}\prod_e p_{m_e(D)}(t)\\
     &=\exp(-1/(2r)-\alpha t^2)+o(1)
\end{align*}
by \cref{prop:input} and \eqref{eq:kappa}. The same estimate holds
at $-t$ and at zero with the corresponding exponent.
Let $B(t)$ be the contribution to $H(t)$ of the diagonals having
some $m_e(D)\ge3$. At least one factor gains the multiplier in
\eqref{eq:gain} and no factor decreases. Consequently
\[
              0\le16t^3 B(t)\le H(-t)-H(t)=o(1).
\]
Here the small quantity is the weight of these diagonals at the
fixed positive parameter $t$. We need no estimate on $B(0)$.

\emph{Extracting the constant term.}
Write $j(D)$ for the number of cells used twice and form the polynomial
\[
 F_n(z)=w\sum_{\substack{D\in\calD_k\\ \max_e m_e(D)\le2}}z^{j(D)} .
\]
Then $F_n(0)=w|\cS_k|$ and, for $0<t<1/(2r^3)$,
\[
 F_n(1-t^2)=H(t)-B(t)=\exp(-1/(2r)-\alpha t^2)+o(1).
\]
Its coefficients are nonnegative and their sum is at most
$H(0)\le2$ for all large $n$. From any sequence of the data with
$n\to\infty$ extract a subsequence on which every coefficient
converges, inserting zeros above the degree. On $|z|\le R<1$ the
tail after degree $j$ is bounded by $2R^{j+1}$. The limit is thus
analytic on the open unit disc. On the interval
$1-1/(4r^6)<z<1$ it equals
$\exp(-1/(2r)-\alpha(1-z))$. By the identity theorem its value at
zero is $c_r$. This proves $F_n(0)=c_r+o(1)$ uniformly, since any
sequence violating this estimate would have such a subsequence.
\end{proof}

\section{The full permanent on group tables}\label{sec:groups}

\subsection{Localization at full size}

Here the three parts have size $N$. Use the uniform probability
norm and inner product on each part. A unit tuple $u=(f,g,h)$
consists of three complex functions of norm one. Write
\[
 \Lambda_T(u)=\frac{1}{N^2}\sum_{x,y,z}T(x,y,z)f(x)g(y)h(z).
\]
Under the probability law $T/N^2$ any two coordinates are
independent uniform. Cauchy--Schwarz gives $|\Lambda_T(u)|\le1$.
A stationary tuple of value $\lambda>0$ satisfies
\begin{equation}\label{eq:stationary}
 \frac1N\sum_{y,z}T(x,y,z)g(y)h(z)=\lambda\ov{f(x)}
\end{equation}
and the other two equations obtained by changing the distinguished
part. Then $\Lambda_T(u)=\lambda$.

We need only two facts about the local terms at full size.
We give the reduction to the estimates for partial diagonals
in~\cite{Partial}. The general stationary formula is discussed
in~\cite{Arrays}.

Fix the absolute constants $\alpha_0,\eps$ of~\cite[(8.1)]{Partial},
writing $\alpha_0$ for the cut-off parameter there. In particular
$0<\eps<10^{-6}$. Starting with the constant tuple $c$, take
a maximal family $\A$ of stationary tuples with $\lambda\ge1-\eps$
in which distinct members have inner products of modulus at most
$12\eps$ in each part. By~\cite[Proposition~3.1 and its proof]{Partial},
$|\A|\le2N$ and the nonconstant members have mean zero in each part.
The proof bounds every separated family and obtains the covering
property by maximality. Thus we may start with any such separated
family containing $c$.

In Euclidean variables $z=(z_1,z_2,z_3)$ write
\[
 Z_{i,x}=\sqrt N\,z_{i,x},\qquad \ell_i=\frac1N\sum_x Z_{i,x},
 \qquad F(z)=N^{3/2}\Lambda_T(z),\qquad Q(z)=\prod_{i,x}Z_{i,x}.
\]
For polynomials homogeneous of degree $N$ in each part put
\[
        [G,H]=\frac{\sum_\gamma \gamma!\,G_\gamma\ov{H_\gamma}}{(N!)^3},
        \qquad G_k=F^k(\ell_1\ell_2\ell_3)^{N-k},
\]
with subscripts denoting monomial coefficients. This pairing is
unitarily invariant in each part. The squarefree coefficient gives
$[G_k,Q]=P_k(T)/V_{N,k}$ by~\cite[Lemma~2.1]{Partial}.
For $u\in\A$, let $\Pi_u$ retain in each part the degrees at most
$\lfloor\alpha_0N\rfloor$ perpendicular to the corresponding unit
vector $u_i/\sqrt N$.

\begin{lemma}\label[lemma]{lem:sectors}
For some absolute $\gamma>0$, uniformly over polystochastic $T$,
\begin{equation}\label{eq:sectors}
 \frac{P_N(T)}{U_N}=\sum_{u\in\A}[\Pi_u F^N,Q]+O(e^{-\gamma N}),
 \qquad
 [\Pi_c F^N,Q]=e^{-\kappa(T)/2}+O(N^{-1}).
\end{equation}
\end{lemma}

\begin{proof}
Use the three-part setting $\mathrm L$ of~\cite{Partial}, with
$n=m=k=N$ in its notation. Proposition~5.2 there permits $k=m$,
giving the first formula. For the second, the central calculation
in~\cite[(9.6) and (9.9)]{Partial} has $a_0=0$ and $b_0=\kappa(T)$.
It too includes $k=m$. The strict inequality $k<m$ in Theorem~C
enters when bounding the remaining terms, which we treat below.
\end{proof}

\subsection{Characters account for the whole family}

Suppose now that $L=L_G$ and $T$ is admissible. For a character
$\chi:G\to\{z\in\C:|z|=1\}$ write
\[
 u_\chi=(\chi(x),\chi(y),\ov{\chi(z)})
\]
on the copies of $x,y,z$. Each product is one on the support of $T$, so $u_\chi$ is
stationary with value one. Indeed, with the first letter fixed the
last two factors multiply to the conjugate of the first, and the
slice has mass $N$. The other two equations follow in the same way.
There are $q$ such characters by duality on $G^{\ab}$, and different
ones are orthogonal in every part.

\begin{lemma}\label[lemma]{lem:character}
The $q$ tuples $u_\chi$ already form a maximal family $\A$.
\end{lemma}

\begin{proof}
Let $u=(f,g,h)$ be any stationary tuple of value at least
$1-\eps$. Since $2T-T_0$ is polystochastic,
\[
 |\Lambda_{T_0}(u)|\ge 2|\Lambda_T(u)|-1\ge1-2\eps.
\]
We show that $f$ has large correlation with a character. Index
rows and columns by the copies in the first and third parts, and put
\[
 M_{xz}=\frac1N\sum_y T_0(x,y,z)g(y).
\]
Here $x,y,z$ denote individual copies. The squared Frobenius norm
of $M$ is at most
\[
            \frac1{N^2}\sum_{x,y,z}T_0(x,y,z)|g(y)|^2=1,
\]
by the line sums in the middle part. In Euclidean coordinates let
$w=\ov f/\sqrt N$, $v=h/\sqrt N$. Then
$|\ip w{Mv}|=|\Lambda_{T_0}(u)|\ge1-2\eps$. Hence the largest
eigenvalue of $MM^*$ is at least $(1-2\eps)^2>1/2$ and is simple,
since the trace is at most one. For a unit eigenvector $a$ at this
eigenvalue, the sum of the other eigenvalues is at most $4\eps$,
so
\[
        (1-2\eps)^2\le\norm{M^*w}^2\le|\ip a w|^2+4\eps .
\]

The rows of $M$ agree on copies of a letter, so the entries of
$a$ agree there as well. Left multiplication by $s\in G$ in the
first and third parts, leaving copy indices fixed, preserves $M$
because $(sx)y=s(xy)$. It follows that $MM^*$ commutes with the
left translations. Its top eigenspace is one-dimensional, so
$a(sx)=\psi(s)a(x)$ with $|\psi(s)|=1$. Applying this twice gives
$\psi(st)=\psi(s)\psi(t)$. Thus $a(x)=\beta\psi(x)/\sqrt N$
on all copies, with $|\beta|=1$. Put $\chi=\ov\psi$. As
$w=\ov f/\sqrt N$, we have
\[
        |\ip f\chi|^2=|\ip a w|^2\ge 1-8\eps,
\]
where the left inner product uses probability measure and the
right one is Euclidean. Thus $u$ cannot be added to the family
while maintaining separation.
\end{proof}

\begin{proof}[Proof of \cref{prop:input}, full size]
Use this family in \cref{lem:sectors}. The diagonal unitary map
$D_\chi$ multiplying the coordinates by the entries of $u_\chi$
sends $c$ to $u_\chi$. It preserves $F$ by the support condition.
It also preserves $Q$, since the multiplier is
\[
                 \left(\prod_{x\in G}\chi(x)\right)^r=1.
\]
Indeed inversion permutes $G$, so the product of the
character values equals its inverse, and $r$ is even.
The map takes parallel and perpendicular components to the
corresponding components at $u_\chi$, giving
\[
        (\Pi_{u_\chi}F^N)(D_\chi z)=(\Pi_c F^N)(z).
\]
Consequently $[\Pi_{u_\chi}F^N,Q]=[\Pi_cF^N,Q]$ exactly.
Equation~\eqref{eq:sectors} gives
\[
 \frac{P_N(T)}{qU_N}
  =e^{-\kappa(T)/2}+O(N^{-1})+O(e^{-\gamma N}/q).
\]
This proves \eqref{eq:test} even when $q=1$. A global error
$o(N)$ before division by $q$ would have been insufficient.
\end{proof}

\begin{remark}\label[remark]{rem:flat}
The specialization to $T_0$ also follows from
Eberhard, Manners and Mrazovi\'c~\cite[Theorem~1.7]{EMM}.
For even $r$, apply their result to the group $H=G\times C_r$
of order $N$ and the pointwise product of three bijections onto
$H$, prescribed to be $(1,t_i)$ at position $i$. In $G^{\ab}$ the
compatibility condition holds by inversion and evenness of $r$.
In $C_r$ it prescribes the sum of the $t_i$, leaving $r^{N-1}$
choices. For each such choice their count is
\[
  \left(\exp(-\operatorname{coll}(t)/N^2)+o(1)\right)
                      rq\,\frac{(N!)^3}{N^N},
\]
where $\operatorname{coll}(t)$ counts equal pairs $t_i=t_j$ with
$i<j$. Averaged over the choices the exponential tends to
$e^{-1/(2r)}$, since the first $N-1$ letters are independent uniform
and the last is determined. The sum of the counts is
$N!r^N P_N(T_0)$, by inverting the third bijection pointwise
and ordering the triples of a diagonal. This yields
\eqref{eq:test} at $t=0$ in the perturbation. The tests at nonzero
parameters also depend on the cell and the three copy indices.
\end{remark}

\section{Omitting two prescribed letters}\label{sec:omit}

\begin{lemma}\label[lemma]{lem:slice}
If a polystochastic array $S$ of order $N$ has one slice all of
whose entries are $1/N$, then $P_N(S)=o(N U_N)$ uniformly.
\end{lemma}

\begin{proof}
Suppose $S(a,y,z)=1/N$ for all $y,z$. Apply \cref{lem:sectors}.
For a nonconstant member $u=(f,g,h)$ of the family, the stationary
equation \eqref{eq:stationary} gives
\[
     \lambda\ov{f(a)}
                 =N^{-2}\Big(\sum_y g(y)\Big)\Big(\sum_z h(z)\Big)=0.
\]
Thus $f(a)=0$. We show that this saves a factor $N^{-1/2}$ in
each such term of \eqref{eq:sectors}.

The operator $D=z_{1,a}\partial_{z_{1,a}}$ is self-adjoint for
the pairing and $DQ=Q$. It commutes with $\Pi_u$, since the
coordinate vector at $a$ is perpendicular to $f$. Indeed we may
include it in an orthonormal basis of the perpendicular space and
both operators are diagonal on the resulting monomials. The
uniform slice gives $\partial_{z_{1,a}}F=\ell_2\ell_3/\sqrt N$.
Hence
\[
 [\Pi_uF^N,Q]=[\Pi_uDF^N,Q]
             =[\Pi_u(Z_{1,a}F^{N-1}\ell_2\ell_3),Q].
\]

Compare the last expression with $[\Pi_uG_{N-1},Q]$.
In the local expansion of~\cite[Section~6.1, (6.4)]{Partial}
write $R_{i,x}$ for the perpendicular part of $Z_{i,x}$.
The zero means give $\ell_i=N^{-1}\sum_x R_{i,x}$, and
$R_{1,a}=Z_{1,a}$. Thus the three factors $\ell_i$ in
$G_{N-1}$ give three free letters. Fixing the first to be $a$
and multiplying by $N$ gives exactly our expression. The
projection keeps or discards an entire list of types independently
of these letters.

For this restriction we need an absolute bound after pairing each
word with $Q$. We spell out where it enters the proof
of~\cite[Proposition~8.1]{Partial}. Expand $j$ of the $N-1$
factors of $F$ into terms containing perpendicular variables.
There are four choices for each, three pairs and one triple.
Put $s=j+3$ and $\beta^2=s/N$. In~\cite[(6.8)]{Partial} the
pairing of each word is bounded in modulus. The row weights
are then taken in absolute value, and Proposition~7.4 there
bounds the resulting nonnegative sum. Consequently the bound
in~\cite[(8.2)--(8.3)]{Partial} for the sum at order $j$,
\[
        4^j\binom{N-1}{j}2^{44s}\beta^{2j+3}R^{-j/6},
\]
holds also for the restricted sum before multiplication by $N$.
Here $R$ is chosen as in~\cite[(8.1)]{Partial}. It equals one
for a fixed initial range of $s$ and is a sufficiently large
absolute constant thereafter.
Since $\binom{N-1}{j}\beta^{2j}\le e^s$ and
$\beta^3=s^{3/2}N^{-3/2}$, summing gives $O(N^{-3/2})$.

After multiplication by $N$ we have $O(N^{-1/2})$ per
nonconstant tuple. There are at most $2N$ of them. The constant
term is bounded by \cref{lem:sectors}, giving $P_N(S)/U_N
=O(1+\sqrt N)=o(N)$.
\end{proof}

\begin{proof}[Proof of \cref{prop:omit}]
We may take $a,b$ in the first part. For $N\ge4$ redistribute the
two slices by putting
\[
 B(x,y,z)=
 \begin{cases}
  1/N & x\in\{a,b\},\\
  (1-2/N)T(x,y,z)+\big(T(a,y,z)+T(b,y,z)\big)/N
                                      & x\notin\{a,b\}.
 \end{cases}
\]
The line sums in the last two parts are one. In the first part,
put $s=T(a,y,z)+T(b,y,z)$ and sum to get
$2/N+(1-2/N)(1-s)+(N-2)s/N=1$.
Write $J$ for the array with every entry $1/N$ and set
\[
 S=(1-1/N)B+J/N,\qquad \ell=(1-1/N)(1-2/N).
\]
Then $S$ is polystochastic, equals $1/N$ on the two slices and
satisfies $S\ge\ell T+1/N^2$ elsewhere.

We mark the entries retained from a partial diagonal. For this
use of distinguished copies in a completion argument see Tang
and Zhao~\cite[proof of Theorem~4.1, equation~(4.9)]{TZ}.
In each full diagonal take $1/N$ on the two slices. On the other
$N-2$ entries expand the product of the lower bounds, keeping
only terms that take $\ell T$ at exactly $k$ entries. All terms
are nonnegative. Every diagonal of size $k$ avoiding $a,b$ occurs
as a marked set. Indeed its $h$ unused letters in the first part
can be matched to the unused letters of the other two parts by
any two bijections. These extra triples may lie outside the support
of $T$. Different marked sets give different terms even if the full
diagonal is the same. Counting just one completion per marked set gives
\[
 P_N(S)\ge \ell^k N^{-2}N^{-2(h-2)}P_k^{a,b}(T).
\]
For $N\ge4$, $\ell^k\ge e^{-6}$ by
$\log(1-x)\ge-2x$ on $[0,1/2]$. It follows from
\cref{lem:slice} that $P_k^{a,b}(T)=o(N^{2h-1}U_N)$.
Since
\[
  \frac{V_{N,N-h}}{U_N}
       =\frac{N^h(N)_h}{(h!)^3}
       \sim\frac{N^{2h}}{(h!)^3},
\]
this is the asserted estimate. The same proof applies to either
other part by a permutation of the coordinates.
\end{proof}

\section{Returning to sets of cells}\label{sec:end}

\begin{proof}[Proof of \cref{thm:group,thm:partial} and \cref{cor:one}]
Apply \cref{prop:simple}. For the projection $S_D$ of
$D\in\cS_k$ write $W(S_D)=\prod_x d_x(S_D)!$.
By \cref{lem:lifts},
\begin{equation}\label{eq:cost}
         (r!)^{3n}K_{r,k}(L)=\sum_{D\in\cS_k}W(S_D).
\end{equation}
The deficits in each part sum to $h=N-k$. Hence
$1\le W(S_D)\le(h!)^3$. For $h=0,1$ every weight is one. This
proves \cref{thm:group} and the case $h=1$ of \cref{thm:partial}.
Positivity of the latter estimate for all sufficiently large $n$
gives \cref{cor:one}.

For fixed $h\ge2$, a weight different from one requires two unused
copies of the same letter. For each of the $3n\binom r2$ possible
pairs, \cref{prop:omit} applied to $T_0$ bounds the number of such
diagonals by $o(r^k V_{N,k}/N)$, since each supported diagonal
has weight $r^{-k}$. Thus the number of exceptional diagonals
is $o(r^k V_{N,k})$. The factor $(h!)^3$ is fixed, so replacing
$W$ by one in \eqref{eq:cost} changes the right side by
$o(r^k V_{N,k})$. This proves \cref{thm:partial}.
\end{proof}

\begin{proof}[Proof of \cref{thm:maximum}]
Delete a marked cell from an $r$-plex. The unique deficient row
and column determine the deleted cell, so
\[
           N K_{r,N}(L)\le K_{r,N-1}(L).
\]
Since $A_{r,N-1}/A_{r,N}=N^2/r=Nn$, the bound follows from
\cref{thm:partial} at $h=1$. For even $r$ and an abelian group,
\cref{thm:group} gives the claimed asymptotic equality since $q=n$.
\end{proof}

\leansection
\section*{Use of artificial intelligence}

The author directed the project and selected the question and results.
Astra 6.3, used through Codex, developed the original arguments.
Astra 6.3 also developed the proof using the two signs and the
uniform slices, wrote the manuscript and the Lean formalization,
and checked references. A separate session of the same model reviewed the
manuscript and derived the two full-size estimates from~\cite{Partial}.
Other sessions reviewed the mathematics and audited the formal statements.
Claude Opus 5.6 (Anthropic) was used for a further literature
search, a last check of the formal statements and small edits of the
text. No human expert has reviewed the proofs.

\end{document}